\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathrsfs,amsmath,amssymb,amsthm,mathtools,esint}
\usepackage[letterpaper,textwidth=15.65cm,textheight=23.9cm,
            centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,array,booktabs,xurl}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={A single window for STFT phase retrieval on every affine lattice},pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng},pdfsubject={Mathematics},pdfkeywords={STFT, phase retrieval, lattice, Fourier-Laplace transform, genericity}}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi

\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\title[A single window for STFT phase retrieval on every affine lattice]{A single window for STFT phase retrieval on every affine lattice}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{.78\linespacing\@plus.25\linespacing\@minus.12\linespacing}%
  {.28\linespacing}{\normalfont\normalsize\bfseries\raggedright}}
\makeatother

\date{}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}

\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\Ima}{\operatorname{Im}}
\begin{document}
\begin{abstract}
We construct one strictly positive real-analytic Schwartz window retrieving every compactly supported complex square-integrable signal and every square-integrable signal with a positive exponential absolute moment on every full-rank affine lattice, even after finite sample deletion. For each prescribed time-tail class we construct a separate universal window and prove that its retrieval windows form a dense $G_\delta$, and give a countable exact Gram characterization for a fixed window and support.
\end{abstract}
\maketitle

\section{Introduction and results}
For \(f,w\in L^2(\R^d)\), use the angular-frequency STFT convention
\[
 V_wf(x,\xi)=\int_{\R^d} f(t) w(t-x)e^{-i\xi\cdot t}\,dt.
\]
The integral is defined by Cauchy--Schwarz at every \((x,\xi)\); for other conventions, replacing the window by its conjugate or rescaling frequency gives an equivalent assertion. Let \(\Lambda=b+A\Z^{2d}\), \(A\in GL_{2d}(\R)\), \(b\in\R^{2d}\), be a full-rank affine lattice. Equality of sampled magnitudes for \(f,g\) should imply \(f=\alpha g\) for some \(|\alpha|=1\), including the zero case, within the stated signal class.

Question 8.6 of Allain et al. \cite{Phasebook} asks for windows allowing recovery of signals of fixed compact support from lattice STFT magnitudes. Grohs, Liehr and Shafkulovska \cite[Problem 1.2 and Theorem 2.1]{GLS} obtain sufficient conditions based on completeness of translates of window products and frequency sampling of support differences, including Gaussian windows and other families. Some such results apply to nonseparable lattices subject to dual-lattice conditions. The full-space obstruction is already established by Grohs and Liehr \cite{GL} in dimension one for all lattices, and in their higher-dimensional work \cite{GL2} for symplectic or separable lattices. We retain restrictions on the signal class and prove a simultaneous positive result for one window on all full-rank affine lattices, without density or orientation assumptions.

\subsection{Simultaneous lattice universality}
Previous work already supplies concrete answers to the support-dependent window/lattice problem underlying Question~8.6. In particular, Grohs--Liehr--Shafkulovska \cite[Proposition 2.2]{GLS} show Gaussian recovery for compact support \(K\) on the product of any spatial lattice with frequency lattice \(\operatorname{diam}(K)^{-1}\mathbb Z^d\) (in their Fourier convention). Their Proposition~2.3 allows nonseparable lattices for band-limited windows if the product of support difference sets fits into a dual fundamental domain. We do not claim either that Question~8.6 previously lacked any positive cases or that their arguments require separable lattices in all cases. Instead, one explicitly given positive analytic Schwartz window here is independent of the signal support, lattice basis, affine offset, density and orientation. The same window treats the larger class with positive exponential absolute moment and tolerates arbitrary finite sample deletion. A separate tail-adapted window and Baire-category result give retrieval in the prescribed time-tail classes. The category theorem does not say that every good window is Schwartz or analytic. The positive theorems concern exact infinite observations: their distant-sample normalizations can amplify absolute noise arbitrarily, and the Gram hierarchy gives only finite-coordinate error bounds. The exact Gram hierarchy characterizes fixed window/lattice tests but is not a finite stopping decision procedure. The known obstructions for unrestricted \(L^2\) remain distinct.

Write
\[
 \mathcal E=\{f\in L^2(\R^d):\ \int |f(t)|e^{\sigma|t|}dt<\infty
                \text{ for some }\sigma>0\}.
\]
It contains every compactly supported square-integrable signal, with location and size of support unrestricted.
\begin{theorem}\label{explicit}
For \(d\ge1\), set \(r(t)=\sqrt{1+|t|^2}\). The window
\begin{equation}\label{window}
 w(t)=\exp[-\sqrt{r(t)}-r(t)(1-\cos(\log r(t)))]
                         (2+\cos(r(t)^{3/2}))
\end{equation}
is real, strictly positive, radial, real analytic and Schwartz. For every full-rank affine lattice and after any finite deletion of samples, its STFT magnitudes determine all signals in \(\mathcal E\) up to one global phase.
\end{theorem}
The argument actually applies to integrable signals satisfying the same exponential absolute moment, whether square integrable or not.

\begin{theorem}\label{tail}
Given any positive sequence \(\epsilon_R\to0\), \(R\in\N\), set
\[
 \mathcal T_\epsilon=\{f\in L^2(\R^d):
  \|\mathbf1_{|t|>R}f\|_2\le C\epsilon_R^s
            \text{ for some }C,s>0\text{ and all }R\in\N\}.
\]
There is a strictly positive real-analytic window in \(L^1\cap L^2\), with all derivatives in \(L^2\), retrieving all of \(\mathcal T_\epsilon\) simultaneously on every full-rank affine lattice after any finite deletion. The class of windows with this retrieval property is a dense \(G_\delta\) in complex \(L^2\), in real \(L^2\), and relatively in the cone of nonnegative real \(L^2\) windows.
\end{theorem}
In particular the corresponding universal retrieval class for arbitrary compact supports is also a dense \(G_\delta\) in those spaces. The category assertion concerns retrieval, not analyticity of every good window. A distinct finite-quadratic-phase window for compact supports is proved in Section 4; a necessary and sufficient hierarchy for any given window is proved in Section 5.

\section{A frequency matching lemma}
Write \(\pi_\xi\) for the projection to the frequency coordinate. For any fixed full-rank affine lattice and every \(\varepsilon>0\), there is \(M_\varepsilon<\infty\) such that for every \(y\in\R^d\) and \(\nu\in\pi_\xi\Lambda\), some \((x,\xi)\in\Lambda\) satisfies
\begin{equation}\label{match}
 |x-y|\le M_\varepsilon,\qquad |\xi-\nu|<\varepsilon .
\end{equation}
To prove this, choose \((x_0,\nu)\in\Lambda\). The linear lattice \(\Lambda_0=A\Z^{2d}\) has finite covering radius \(C\), as follows by rounding \(A^{-1}\) of a target to the nearest integer vector. Approximate \((y-x_0,0)\) by \((u,\eta)\in\Lambda_0\) to within \(C\). The bounded set of all such possible \(\eta\in\pi_\xi\Lambda_0\cap\overline B(0,C)\) admits a finite \(\varepsilon\)-net with points in the set by total boundedness; choose one lattice lift for each net point. Subtract the corresponding lift from \((x_0+u,\nu+\eta)\). The frequency error is below \(\varepsilon\); the time error is bounded by \(C\) plus the largest norm of the finitely many lift time coordinates, giving \eqref{match} without assuming a discrete or dense frequency projection.

Use \(\psi(x)=r(x)^{3/2}\) and \(p(x)=\nabla\psi(x)=\tfrac32 x r(x)^{-1/2}\). Differentiating gives
\[
 Dp(x)=\tfrac32 r^{-1/2} I-\tfrac34 r^{-5/2}xx^{\mathsf T}.
\]
The tangential eigenvalue of \(Dp(x)\) is \(\tfrac32 r^{-1/2}\) and its radial eigenvalue is \(\tfrac34 r^{-1/2}(1+r^{-2})\). Both are positive; at zero the common eigenvalue is $3/2$. Along a ray the magnitude $\frac32 R(1+R^2)^{-1/4}$ has positive derivative and tends to infinity. Thus \(p\) is a global radial diffeomorphism, whose inverse derivative at large image radii of order \(\sqrt R\) is \(O(\sqrt R)\). Given a unit vector \(v\), \(\lambda\in\R^d\), and real \(\theta\), choose \(\varepsilon_j=1/j\) and increasing integers \(k_j\) so that
\[
 R_j=e^{2\pi k_j+\theta}\longrightarrow\infty,\qquad
 \sqrt{R_j}\ge j(1+M_{\varepsilon_j}).
\]
Using the affine lattice covering property, take \(\nu_j\in\pi_\xi\Lambda\) within \(C\) of \(\lambda-p(R_jv)\). Then \(y_j=p^{-1}(\lambda-\nu_j)\) satisfies \(y_j=R_jv+O(\sqrt{R_j})\): indeed the straight segment connecting \(\lambda-\nu_j\) and \(p(R_jv)\) stays at radius comparable to \(\sqrt{R_j}\), so the inverse derivative estimate applies. Choose \((x_j,\xi_j)\) by \eqref{match} at \(y_j,\nu_j\). The forward derivative satisfies \(Dp=O(R_j^{-1/2})\) on the time segment since it stays at radius comparable to \(R_j\), yielding
\begin{equation}\label{seq}
 x_j=R_jv+O(\sqrt{R_j}),\qquad \xi_j+p(x_j)\to\lambda .
\end{equation}
In particular these points escape any finite deletion. This matching argument only uses a bounded covering radius and the property \eqref{match}. Sample perturbations on this sequence by \(o(\sqrt{R_j})\) in time and \(o(1)\) in frequency preserve the limits; this is a sequence criterion, not a uniform noisy recovery statement.

\section{Proof of the explicit-window theorem}
Set \(H(s)=\sqrt s+s(1-\cos\log s)\) for \(s\ge1\) and \(h(x)=H(r(x))\), so \eqref{window} is \(e^{-h}(2+\cos\psi)\). It is positive because \(2+\cos\psi\ge1\); all its factors are real analytic on \(\R^d\) since \(r\ge1\). On large radii the derivatives of \(r\), logarithm, trigonometric factors, and real power functions involved in every fixed differentiation order grow at most polynomially (by repeated product and chain rules). Since \(H(s)\ge\sqrt s\), this dominates every inverse polynomial, proving the Schwartz property.

Take \(0<\theta<1/100\) in \eqref{seq}. Then \(x_j/r(x_j)\to v\), \(\log r(x_j)-2\pi k_j\to\theta\), and
\[
 H'(r(x_j))\to \rho=1-\cos\theta+\sin\theta .
\]
Indeed \(H'(s)=1/(2\sqrt s)+1-\cos\log s+\sin\log s\). The Hessian of \(h\) is \(O(r^{-1})\) (use bounded \(H'\), \(H''=O(1/s)\), and the derivatives of \(r\)); that of \(\psi\) is \(O(r^{-1/2})\). For fixed \(t\), Taylor expansion along the large-radius segment from \(x_j\) to \(x_j-t\) gives
\begin{equation}\label{pointwise}
 e^{h(x_j)-h(x_j-t)}\to e^{\rho v\cdot t},\qquad
 \psi(x_j-t)-\psi(x_j)+p(x_j)\cdot t\to0 .
\end{equation}

For unbounded-support signals a global dominating weight is needed. Write \(s=r(x_j)\), \(u=r(x_j-t)\); \(|s-u|\le|t|\) since \(r\) is 1-Lipschitz. For all sufficiently large \(j\),
\begin{equation}\label{dom}
 H(s)-H(u)\le 5\theta |t|\qquad(t\in\R^d).
\end{equation}
If $|s-u|\le\theta s$, then $(1-\theta)s\le q\le(1+\theta)s$ for intermediate $q$. Since $|\log(q/s)|\le 3\theta/2$ and $|\log s-2\pi k_j|\le3\theta/2$ for large $j$, one has
\[
 |H'(q)|\le\frac1{2\sqrt{(1-\theta)s}}+\frac92\theta^2+3\theta<5\theta
\]
once the first summand is smaller than $\theta$. If $|s-u|>\theta s$, first fix $\theta$ and then take $j$ large enough that $s^{-1/2}<\theta^2$ and $1-\cos\log s<\theta^2$, possible by the stated limits. As $H(u)\ge0$,
\[
 H(s)-H(u)\le H(s)=s(s^{-1/2}+1-\cos\log s)
 <2\theta^2s< 3\theta|s-u|\le3\theta|t|.
\] This proves the estimate.

For \(f\) with exponential absolute moment \(\sigma>0\), choose additionally \(5\theta<\sigma\). Define its Fourier--Laplace transform by
\[
 F(z)=\int f(t)e^{-iz\cdot t}dt,\qquad z\in\C^d,\quad
 |\operatorname{Im}z|<\sigma .
\]
It is holomorphic on this tube: derivatives under the integral on a smaller compact tube are dominated by the given weighted absolute moment, since any polynomial factor is bounded by an arbitrarily small exponential margin. Write \(F_v(\eta)=F(\eta+i\rho v)\). The window is even, so \(w(t-x_j)=w(x_j-t)\). Expand its cosine into its two exponential terms. By \eqref{pointwise} and \eqref{dom}, the differences between the scaled amplitude and its limit, after multiplication by \(f\), tend to zero in \(L^1\); the same holds after multiplication by the exponentiated phase remainder because it is bounded by one. Thus we may replace all nonlinear factors by their limits, with error independent of the remaining real modulation frequencies:
\begin{align*}
 e^{h(x_j)}V_w f(x_j,\xi_j)
 ={}&2F_v(\xi_j)
   +\frac12 e^{i\psi(x_j)}F_v(\xi_j+p(x_j))\\
   &+\frac12 e^{-i\psi(x_j)}F_v(\xi_j-p(x_j))+o(1).
\end{align*}
From \eqref{seq}, \(|p(x_j)|\to\infty\), \(\xi_j+p(x_j)\to\lambda\), so both \(|\xi_j|\), \(|\xi_j-p(x_j)|\) tend to infinity. The first and last terms vanish by the Riemann--Lebesgue lemma for the integrable function \(f e^{\rho v\cdot t}\); continuity gives
\begin{equation}\label{complexmod}
 2e^{h(x_j)}|V_wf(x_j,\xi_j)|\to|F(\lambda+i\rho v)|.
\end{equation}
If two signals have identical retained magnitudes, choose \(\sigma\) common to both. Equation \eqref{complexmod} gives their equal moduli on the open tube region with \(0<|\operatorname{Im}z|<c\) for some \(c>0\), because \(\rho(0)=0,\rho'(\theta)=\sin\theta+\cos\theta>0\) and \(v\) ranges over the unit sphere. If one Fourier--Laplace transform is identically zero the equality implies the other is zero. Otherwise, on a nonempty ball where the denominator is nonzero, the ratio is analytic with modulus one, hence constant (restrict to complex lines or use the open mapping theorem). The holomorphic identity theorem on the connected common tube then extends the relation everywhere, and Fourier uniqueness on its real slice yields \(f=\alpha g,|\alpha|=1\). The ball argument does not require the open tube with the real slice removed to be connected in dimension one. This proves Theorem \ref{explicit}.

Compact support eliminates the need for \eqref{dom}; the argument only needs square integrability of the chosen window, local vanishing Hessian of the exponent along the selected radii, and an open interval of supported limiting logarithmic slopes. In the stated construction one may also replace the phase \(r^{3/2}\) by \(r^\kappa\), \(1<\kappa<2\): the inverse derivative is \(O(R^{2-\kappa})\) and the matching errors can be made \(o(R^{2-\kappa})\) by choosing the radii sufficiently large, giving the same argument. This illustrates the role of subquadratic curvature and variable decay.

\section{A finite quadratic-phase construction}
For \(c\in\R\), let \(P_c(x,\xi)=\xi+cx\). A different explicit window for compact support can be constructed using finitely many such shears.

\begin{proposition}\label{projections}
For distinct primes \(p_1,\ldots,p_{3d}\), every full-rank affine lattice \(\Lambda\) has at least one dense projected set \(P_c\Lambda\) with
\[
 c\in\{0,\sqrt{p_1},\ldots,\sqrt{p_{3d}}\}.
\]
Conversely, for every list of at most \(3d\) real slopes, there is a full-rank lattice on which none of the corresponding projections is dense. Thus \(3d+1\) is optimal for this projection guarantee.
\end{proposition}
\begin{proof}
Translation of the lattice does not change density. Write its dual (integer pairing) as \(\Lambda_0^*=\{(Ck,Dk):k\in\Z^{2d}\}\), where the \(d\)-row matrices \(C,D\) stacked form an invertible matrix. The closure of an additive subgroup of \(\R^d\) is either the whole space or annihilated modulo integers by some nonzero linear functional. Here is an elementary justification: let \(E\) be the largest vector subspace in the closed subgroup. Projection to \(E^\perp\) remains a closed subgroup, since subtracting the \(E\) component stays in the original group; if not discrete, take nonzero elements tending to zero with unit directions tending to a limit, and approximate any multiple of that direction by integer multiples of the elements. This produces a new line, contradicting maximality. The discrete subgroup in \(E^\perp\) is a lattice in its linear span, and a nonzero integer-valued functional exists on that span if nontrivial, or on its orthogonal complement otherwise. Extend it to vanish on \(E\); if the closed subgroup is proper, \(E^\perp\ne0\). Applied to \(P_c\Lambda_0\), this says it is not dense precisely when some nonzero \(y\) has \((cy,y)\in\Lambda_0^*\), or
\begin{equation}\label{dualproj}
 Ck=c Dk\quad\text{for some }0\ne k\in\Z^{2d}.
\end{equation}
The converse follows immediately by evaluating that functional.

If all the prescribed slopes failed, choose such witnesses \(k_j\). In \(\R^{4d}\), the row vectors \((k_j^T,-c_j k_j^T)\) are orthogonal to the \(d\) independent concatenated rows of \((C,D)\); hence those \(3d+1\) vectors are dependent. In a nontrivial dependence, a vector corresponding to some \(c_j=\sqrt{p_j}\) has nonzero coefficient (the single vector for zero slope is nonzero). That vector belongs to the real span of the others, defined over \(K_j=\mathbb Q(\sqrt{p_i}:i\ne j)\). Its orthogonal complement has a basis with coefficients in \(K_j\) by Gaussian elimination. Pairing any such basis vector with \((k_j^T,-\sqrt{p_j} k_j^T)\) gives zero; since \(\sqrt{p_j}\notin K_j\), both coefficients of this equality vanish. Thus each of \((k_j^T,0),(0,k_j^T)\) belongs to the span of the others, forcing \(Ck_j=Dk_j=0\), impossible by invertibility. The required field independence can be proved inductively starting with $K=\mathbb Q$ and the basis $1$: products of subsets of distinct prime roots are a basis of the multiquadratic field, with independent sign-flip automorphisms. If a new prime root belonged to the field, its image under each sign flip would be one of its two signs. It would therefore be a simultaneous eigenvector of the sign flips. Each basis monomial has a distinct character, given by the subset of roots occurring in it, so comparison of its nonzero coordinates forces a single monomial. Squaring would then give $p_j=q^2\prod_{i\in I}p_i$ with rational $q$, impossible since the $p_j$-adic valuation on the right is even and on the left is one. Adjoining the root gives the next basis and the sign automorphisms. This establishes the first assertion.

For the second, distribute the distinct prescribed slopes among \(d\) groups of at most three, completing each group with distinct extra slopes if necessary. On the coordinate plane \((x_i,\xi_i)\), take vectors along the first two prescribed directions \((c,1)\), rescaled so that their sum lies on the third direction. This is possible since the two vectors are independent and the third direction has nonzero components in both. Use the two vectors as a dual-lattice basis there. Their sum is itself in the dual lattice. The direct sum of these plane dual lattices is full rank, and its dual lattice satisfies \eqref{dualproj} at all the prescribed slopes.
\end{proof}

Now take the positive real analytic Schwartz window
\[
 w_q(x)=e^{-r(x)}\left(3d+1+\sum_{j=1}^{3d}\cos(\sqrt{p_j}|x|^2/2)\right).
\]
For any lattice choose a dense projection slope \(c\) given by Proposition \ref{projections}. The shear \((x,\xi)\mapsto(x,\xi+cx)\) is invertible, hence produces another affine lattice. Apply \eqref{match} to that lattice, first choosing projected frequency within \(1/j\) of \(\lambda\in\R^d\) by density, then choosing the target time along a unit direction \(v\) at distance larger than \(j(1+M_{1/j})\). The resulting sequence satisfies \(|x|\to\infty\), \(x/|x|\to v\), \(\xi+cx\to\lambda\).

Expand the window as a finite combination of chirps \(a_b e^{ib|x|^2/2}\) times \(e^{-r(x)}\), with \(b=0,\pm\sqrt{p_j}\) and \(a_c\ne0\). For compactly supported \(f\) define
\[
 F_b(z)=\int f(t)e^{ib|t|^2/2}e^{-iz\cdot t}dt .
\]
Uniformly on the support, \(r(x)-r(x-t)\to v\cdot t\), so after normalization by \(e^{r(x)}\) the measurement equals the sum of \(a_b e^{ib|x|^2/2}F_b(\xi+bx+iv)\) up to \(o(1)\). By the Riemann--Lebesgue lemma all terms with \(b\ne c\) vanish, since \(\xi+bx=(\xi+cx)+(b-c)x\) escapes. Consequently the normalized magnitude converges to \(|a_c|\cdot|F_c(\lambda+iv)|\). For two signals with identical samples, the two corresponding entire transforms therefore have equal moduli on the sheets \(v=\pm e_i\), for each coordinate vector \(e_i\).

We prove that these finitely many sheets suffice. Write \(F,G\) for the two transforms and \(F^\#(z)=\overline{F(\overline z)}\). The reflected functions are entire because conjugating each coefficient in a local power series around the conjugate point preserves convergence. On $z=\lambda+ie_i$, the relation $\overline z=z-2ie_i$ gives $|F(z)|^2=F(z)F^\#(z-2ie_i)$; on the negative sheet use $z+2ie_i$ instead. Equal moduli on the real translates yield
\[
 F(z)F^\#(z-2ie_i)=G(z)G^\#(z-2ie_i),\qquad
 F(z)F^\#(z+2ie_i)=G(z)G^\#(z+2ie_i)
\]
as entire identities: each initially holds on its corresponding sheet, and one-variable identity theorems applied successively along the coordinates extend it to all \(\C^d\). If one transform vanishes identically, so does the other. Otherwise the ratios can be compared in the meromorphic function field:
\[
 \frac{F^\#(z-2ie_i)}{G^\#(z-2ie_i)}
 =\frac{G(z)}{F(z)}
 =\frac{F^\#(z+2ie_i)}{G^\#(z+2ie_i)} .
\]
Thus $F^\#/G^\#$ has period $4ie_i$; conjugate reflection gives period $-4ie_i$ and hence also $4ie_i$ for $F/G$. Choose a real \(\lambda_0\) with \(G(\lambda_0+4ik)\ne0\) for every \(k\in\N_0^d\): each forbidden set is closed by continuity and has empty interior: vanishing on a real open rectangle of this translated slice would imply vanishing everywhere by successive one-variable identity theorems. Since $G$ is nonzero, Baire's theorem on the complete real space excludes the countable union. Thus \(F/G\) has the same value \(\alpha\) at all those points. Inverting the definition of the transforms, this gives
\[
 \int(f-\alpha g)(t)e^{ic|t|^2/2-i\lambda_0\cdot t}
                \prod_i(e^{4t_i})^{k_i}\,dt=0
       \qquad(k\in\N_0^d).
\]
The functions \(e^{4t_i}\) separate points on the common compact support; their polynomial algebra contains constants and is closed under conjugation. By Stone--Weierstrass it is dense in the continuous functions on that compact set. Hence the finite complex measure with the displayed density vanishes. This proves \(f=\alpha g\); the equality of moduli of nonzero transforms requires \(|\alpha|=1\). This construction works in every dimension, also allowing arbitrary finite deletion, but uses compact support for the moment argument. Proposition \ref{projections} proves optimality of the number of slopes for its own algebraic projection guarantee only; not a lower bound on the number of terms of a general universal window.

\section{An exact Gram hierarchy for a fixed window}
Let now \(w\in L^2(\R^d)\) be arbitrary, \(K\) a bounded measurable support set and \(\mathcal H=L^2(K)\) with the inner product linear in the second argument. For sample \(z=(x,\xi)\), put
\[
 h_z(t)=\mathbf1_K(t)\overline{w(t-x)}e^{i\xi\cdot t},
 \quad V_w f(z)=\langle h_z,f\rangle.
\]
Enumerate countable sample vectors as \(h_1,h_2,\ldots\) and take an orthonormal basis \(e_1,e_2,\ldots\). The zero space is trivial (otherwise the non-atomic Lebesgue space is infinite dimensional). For any Hilbert vectors, define
\[
 d(a,b)^2=\|a\|^2+\|b\|^2-2|\langle a,b\rangle|
             =\min_{|\alpha|=1}\|a-\alpha b\|^2.
\]
Let \(G\) be the Gram matrix of the ordered list \((e_1,\ldots,e_m,h_1,\ldots,h_N)\). For \(\tau\ge0\), define the finite program
\begin{equation}\label{gram}
 \begin{split}
 D_{m,N}(\tau)=\max\ &d(a_{1:m},b_{1:m})\\
 \text{subject to }&a,b\in\C^{m+N},\quad
        G-aa^*\succeq0,\quad G-bb^*\succeq0,\\
 &\big||a_{m+j}|-|b_{m+j}|\big|\le\tau\quad(1\le j\le N).
 \end{split}
\end{equation}
This is a compact finite real algebraic optimization (the moduli and objective can be expressed using nonnegative square-root variables). Singular Gram matrices are permitted. Algebraic input can be treated by real closed field quantifier elimination; for arbitrary real coefficients a strict bound can be tested by approximate coefficients with margin using upper semicontinuity below. No effective exact test of an unspecified real number is assumed.

\begin{theorem}\label{gramtheorem}
The fixed countable observations retrieve every \(f\in\mathcal H\) up to global phase if and only if
\begin{equation}\label{quant}
 \forall m\ge1\quad\exists N\ge m\quad D_{m,N}(1/N)<1/m .
\end{equation}
For any fixed \(m\), injectivity implies \(D_{m,N}(1/N)\to0\) as \(N\to\infty\).
\end{theorem}
\begin{proof}
If the ordered list of vectors is \((u_i)\), the condition \(G-aa^*\succeq0\) is equivalent to the existence of \(f\in\mathcal H\) with \(\|f\|\le1\) and \(a_i=\langle u_i,f\rangle\). Necessity is Cauchy--Schwarz. Conversely, put $G_{ij}=\langle u_i,u_j\rangle$ and test the matrix inequality on $c\in\C^{m+N}$. Then
\[
 \left|\sum_i\overline{c_i}a_i\right|^2
 =c^*aa^*c\le c^*Gc=\left\|\sum_i c_i u_i\right\|^2.
\]
Consequently a zero linear combination of the $u_i$ forces a zero coefficient pairing. The map $\sum_i c_i u_i\mapsto\sum_i\overline{c_i}a_i$ is well-defined, conjugate-linear and of norm at most one, without any nonsingularity assumption. Its Riesz representative in that span is the desired vector. Thus the optimization retains all possible joint low-coordinate and observed values of any signal on the unit ball; it does not project the signal away from the high-dimensional tail.

If injectivity holds but for some fixed \(m\), \(D_{m,N}(1/N)\) does not tend to zero, choose a subsequence with positive lower bound and pairs realizing the maxima, lifting each pair to the unit ball. Weak sequential compactness yields simultaneous weak limits. Each fixed sample has convergent values, and eventually belongs to the first \(N\), so the limits have identical magnitudes. The first \(m\) coefficients also converge, with their phase distance bounded below by the positive constant, contradicting equivalence. This proves the limit and \eqref{quant}. Conversely, normalize two equal-data signals jointly into the unit ball. For each \(m\), \eqref{quant} bounds their first \(m\) coordinate phase distance by \(1/m\). Since the coordinate projections tend strongly to the identity, the explicit formula for the distance gives full phase distance zero.
\end{proof}
The formulation extends to any sampling set by taking a countable dense subset of it, since time-frequency shifts are strongly continuous in \(L^2\), making the measurements continuous in the sample locations. It also supplies a finite-observation error for low coordinates: if the signals have norm at most \(M>0\) and the first \(N\) measured magnitudes of each candidate differ from given data by at most \(M\tau/2\), their projected distance is at most \(MD_{m,N}(\tau)\). There is no assertion of a uniform bound for the unresolved high coordinates.

\subsection{Selecting a lattice using nested rational boxes}
Suppose \(K\subset\{|t|\le R\}\). Enumerate \(k_j\in\Z^{2d}\) once and for all. Initially fix \(b=0\), so sample vectors are at \(A k_j\). Use closed parameter boxes \(J\subset GL_{2d}(\R)\) with rational centers \(Q\) and rational endpoints, and let \(\delta_J\) be an upper bound for \(\|A-Q\|_{\mathrm{op}}\) on \(J\), for example the Euclidean norm of its entrywise half widths. Put \(L_N=\max_{j\le N}|k_j|\). Let \(u\) range over a fixed countable dense family in \(L^2\) of \(H^1\) functions (finite Hermite expansions with rational real and imaginary coefficients suffice). At level \(m\), retain boxes with witnesses \(N\ge m,u\) satisfying
\begin{align}
 \operatorname{diam}(J)&\le2^{-m},&
 D_{m,N}^{Q}(1/N)&<1/m,\\
 2\big[2\|w-u\|_2+
 \delta_J L_N(\|\nabla u\|_2+R\|w\|_2)\big]&<1/N.&&
 \label{box}
\end{align}
The last expression bounds twice the error of each of the first $N$ sample vectors: split the shifted-modulated difference by adding the vector with the new time shift and old modulation; each modulation is an isometry, so the triangle inequality gives the sum of the independent translation and modulation terms. In fact the time translation error is bounded by \(2\|w-u\|_2+\|\nabla u\|_2\delta_JL_N\), using the fundamental theorem along translation increments for \(H^1\); the frequency modulation error on \(K\) is at most \(R\delta_J L_N\|w\|_2\) by \(|e^{is}-1|\le|s|\). Conjugation does not affect the norm.

\begin{proposition}\label{boxtheorem}
An admissible full-rank lattice exists exactly when the retained boxes have an infinite nested path, one box at each level, with successive boxes contained in their predecessor.
\end{proposition}
\begin{proof}
An infinite path has a common unique parameter by closed compact nesting and shrinking diameters; it belongs to the first invertible box. If two unit-ball signals have equal measurements there, move the vectors to the center of a box at level \(m\). Their modulus differences for the first \(N\) are less than \(1/N\) by \eqref{box}; hence their first \(m\) coordinate distance is less than \(1/m\). The proof of Theorem \ref{gramtheorem} gives equality up to phase.

Conversely, a good parameter \(A\) satisfies the strict condition \eqref{quant} for each \(m\). For a fixed witness \(N\), \(D_{m,N}\) is upper semicontinuous in the Gram matrix: if Gram matrices converge, optimizing coordinates lie in one bounded set by the diagonal inequalities, so extract a convergent subsequence; the positive semidefinite constraints and tolerance inequalities are closed. Limits satisfy the same constraints and the continuous objective passes to the limit. The Gram matrix depends continuously on the parameter by continuity of time-frequency shifts. Thus the strict inequality remains true in a neighborhood of \(A\). Choose \(u\) with \(4\|w-u\|_2<1/N\), then a sufficiently small rational closed box containing \(A\) in its interior, inside that neighborhood and the preceding box interior, with the diameter and error constraints in \eqref{box}. Proceed level by level to obtain the path.
\end{proof}
For rectangles restrict the matrices to positive diagonal parameters; for affine translation include \(b\) in the boxes and replace \(L_N\) by \(L_N+1\) with a corresponding bound on the translation coordinate error. The nesting requirement is essential: arbitrary independent feasible boxes at every level, or finite paths of unbounded length in an infinitely branching tree, do not imply a single infinite path. This is a countable necessary and sufficient characterization, not a finite termination claim.

For all affine lattices simultaneously, on each compact parameter family \(\|A\|,\|A^{-1}\|,|b|\le l\) one may instead require a common \(N\) for each \(m\) in \eqref{quant}. If not, take bad parameters and unit-ball witnesses along \(N\to\infty\). Extract convergent parameters and weakly convergent candidates. For any fixed sample the vector converges strongly, so pairing with the weakly convergent bounded candidates passes to the limit. The limiting same-data pair has positive low-coordinate distance, contradicting the asserted injectivity.

\subsection{One-dimensional rectangles}
For \(K=[-B,B]\) and a fixed time step \(a>0\), existence of a frequency step \(b>0\) giving injectivity is equivalent to injectivity for \(a\Z\times\R\), which is equivalent to injectivity for every \(0<b\le\pi/(2B)\). The first direction uses inclusion. For the other, for each time \(ak\) the product \(u(t)=f(t)w(t-ak)\) is integrable and supported in \(K\). The autocorrelation \(u*\widetilde u\), \(\widetilde u(t)=\overline{u(-t)}\), is integrable and supported in \([-2B,2B]\), with Fourier transform \(|\widehat u|^2\). The samples at frequency multiples of \(b\) give all its Fourier-series coefficients on period \(2\pi/b\), up to the common normalization. If this period is at least \(4B\), distinct translates of its support overlap in at most a null set. Uniqueness of integrable Fourier series therefore identifies the original autocorrelation, and hence all continuous frequencies, from these samples. This reasoning works at the endpoint and also with a fixed frequency offset in each time slice by modulating its autocorrelation. It reduces choosing a rectangular lattice to choosing only its time step; it does not exclude coarser frequency sampling for some windows as above.

\section{Arbitrarily slow prescribed time tails}
Theorem \ref{tail} requires a separate placement construction since the analytic normalization in Section 3 may grow too rapidly for signals with a slow tail. We will implant normalized observations of positive localized test functions.

\subsection{Uniform finite placement for all bounded lattice parameters}
Fix an integer \(j\ge1\) and \(\delta>0\). There is a finite collection of time centers \(X_l\) such that whenever \(\|A\|\le j\) and \((x_0,\eta)\in b+A\Z^{2d}\) satisfies \(|x_0|\le j\), some sample \((x,\xi)\) and one of the centers satisfy
\begin{equation}\label{finiteplacement}
 |x-X_l|<\delta,\qquad |\xi-\eta|<\delta .
\end{equation}
Moreover all centers can be required arbitrarily far from the origin and mutually separated by arbitrary prescribed distances, with the number of centers independent of these distance requirements. Indeed take a finite \(\delta/3\)-net \(a_q\) of \(\{|x_0|\le j\}\) and an integer \(M>3j\sqrt{2d}/\delta\). For each net point use \(M^{2d}\) centers
\[
 a_q+lD_q e_1,\qquad 1\le l\le M^{2d},
\]
where positive \(D_q\) are free. In the torus \(\R^{2d}/\Z^{2d}\), consider the \(M^{2d}+1\) elements \(l A^{-1}(D_qe_1,0)\), \(0\le l\le M^{2d}\). Partition its unit cube into \(M^{2d}\) boxes of side \(1/M\). Two points share a half-open box (using representatives in $[0,1)^{2d}$), so their coordinate differences after subtraction of an integer vector are each below $1/M$. Label the positive difference of their indices by $l$; multiplying the vector difference by $A$ produces a positive $l$ in the required range and $k\in\Z^{2d}$ with \(\|Ak-l(D_qe_1,0)\|\le j\sqrt{2d}/M<\delta/3\). Add \(Ak\) to the available sample \((x_0,\eta)\) and choose \(a_q\) within \(\delta/3\) of \(x_0\). This proves \eqref{finiteplacement}. Taking \(D_q\) large successively makes the groups and within-group centers mutually as distant as needed while leaving their number unchanged. This is simultaneous over the uncountable bounded lattice family, without a bound on \(A^{-1}\).

\subsection{Constructing the window}
Choose a countable dense subset of nonnegative real \(L^2(\R^d)\) consisting of finite sums of shifted Gaussian functions with positive coefficients. Such a family exists by compact truncation, convolution with a Gaussian approximate identity, approximation of the convolution by finite positive Riemann sums and rational approximation of parameters. List its elements as \(U_j\), each repeated infinitely often. By strong continuity, select \(0<\delta_j<1\) with
\begin{equation}\label{Ucont}
 \|U_j(\cdot-u)e^{-iv\cdot(\cdot)}-U_j\|_2<1/j
       \quad(|u|,|v|<\delta_j).
\end{equation}
Use the preceding placement result with \(j,\delta_j\); its finite number of centers \(N_j\) is known before locating them. Start from the positive Gaussian \(w_0(t)=e^{-|t|^2}\), and construct
\[
 W_j(t)=a_j\sum_{l=1}^{N_j}U_j(t+X_{jl}),\qquad
 w=w_0+\sum_{j\ge1}W_j,\qquad a_j>0 .
\]
At stage \(j\) first choose \(a_j\) sufficiently small that the \(L^1\) norm, all \(L^2\) derivative norms through order \(j\) (including order zero), and the supremum of \(|W_j(z)|\) on the complex tube \(|\operatorname{Im}z|\le j\) are each at most
\begin{equation}\label{small}
 2^{-j}\min\big(\{1\}\cup\{a_i/i:1\le i<j\}\big).
\end{equation}
This can be done independently of the real shifts: each translated Gaussian has the same global \(L^1\) and derivative norms, and a uniform supremum bound on a fixed imaginary tube: for a real center $a$ and $c>0$,
\[
 \left|e^{-c\sum_k(z_k-a_k)^2}\right|
 =e^{-c|\Rea z-a|^2+c|\Ima z|^2}\le e^{cj^2}
 \quad (|\Ima z|\le j).
\]
This bound is independent of the real center. The sum has at most \(N_j\) times the appropriate bounds. Consequently for each fixed \(j\), \(\sum_{i>j}\|W_i\|_2<a_j/j\), while the whole series converges in \(L^1\), all fixed Sobolev norms, and uniformly on compact complex sets to an entire function. Since terms are nonnegative on real input and \(w_0>0\), the window is strictly positive.

Choose next an integer \(R_j\ge j\) so large that \(\epsilon_{R_j}<1\), \(\epsilon_{R_j}^{1/j}<a_j/j\), and \(\|\mathbf1_{|t|>R_j}U_j\|_2<1/j\). Such a choice is possible by the prescribed decay and square integrability. Finally place the centers with \(|X_{jl}|>j\) and all the required pairwise and interstage separation so that uniformly for \(|x-X_{jl}|<\delta_j\),
\begin{equation}\label{isolate}
 \left\|\mathbf1_{|t|\le R_j}\left[
 (w_0+\sum_{i\le j}W_i)(t-x)-a_jU_j(t-x+X_{jl})\right]\right\|_2<a_j/j .
\end{equation}
To see this, the expression is a finite sum of preceding \(L^2\) translates and the other current translates. The mass of any fixed \(L^2\) function in a ball of fixed radius centered sufficiently far from zero tends uniformly to zero by the tail integral. Require the distances between current centers, and from the previous centers and origin, to make each of these finitely many bounds small enough that their sum is below \(a_j/j\). The placement lemma ensures these requirements do not enlarge the required count \(N_j\); thus they do not invalidate the earlier choice of \(a_j\).

Fix an arbitrary affine lattice and any chosen frequency \(\eta\in\pi_\xi\Lambda\). Pick a lift \((x_0,\eta)\in\Lambda\). For each sufficiently large \(j\), the bounds \(\|A\|,|x_0|\le j\) hold. Along a subsequence on which \(U_j=U\) is any one of the prescribed tests, choose a sample \((x_j,\xi_j)\) with \eqref{finiteplacement}. On the ball \(|t|\le R_j\), the contribution of all later terms and all earlier/current unwanted terms, after division by \(a_j\), gives an integral error at most \(2\|f\|_2/j\), by \eqref{small}, \eqref{isolate} and Cauchy--Schwarz. Estimate \eqref{Ucont} adds at most \(\|f\|_2/j\) for replacing the desired local test by \(U\) and the frequency by \(\eta\). Its omitted outside-ball target contribution is at most another \(\|f\|_2/j\). Meanwhile if \(f\in\mathcal T_\epsilon\), the outside-ball original integral, divided by \(a_j\), has modulus at most
\[
 a_j^{-1}\|w\|_2 C\epsilon_{R_j}^s\le C\|w\|_2/j
 \qquad (1/j\le s),
\]
by the choice of \(R_j\) and \(\epsilon_{R_j}<1\). Therefore along that subsequence,
\begin{equation}\label{positive}
 |V_wf(x_j,\xi_j)|/a_j\longrightarrow
         \left|\int f(t)U(t)e^{-i\eta\cdot t}dt\right|.
\end{equation}
Since \(|x_j|>j-1\), any finite deletion is irrelevant. By the density of the positive tests, the sampled magnitudes determine the right side of \eqref{positive} for all nonnegative \(U\in L^2(\R^d)\), at every achievable frequency of the chosen lattice. In particular this construction needs no dense projection.

\subsection{Two distinct frequencies determine the complex rank-one kernel}
If two signals have the same magnitudes, let
\[
 D(t,u)=f(t)\overline{f(u)}-g(t)\overline{g(u)}.
\]
For each fixed achievable \(\eta\) the equality in \eqref{positive} for \(U,V,U+V\) with real nonnegative tests, after squaring and subtracting, gives
\[
 \iint U(t)V(u)\operatorname{Re}(e^{-i\eta\cdot(t-u)}D(t,u))dtdu=0 .
\]
Indeed expanding the squared moduli produces two conjugate cross terms by the Hermitian symmetry of \(D\). Positive tests span real \(L^2\) by positive and negative parts, and tensor products span a dense subspace of real \(L^2(\R^{2d})\). The kernel belongs to this space after taking the real part by Cauchy--Schwarz; hence the real expression vanishes almost everywhere. Choose two distinct achievable frequencies \(\eta_1,\eta_2\), which exist because a full-rank lattice projects onto a subgroup spanning the frequency vector space. The two real equations for \(\operatorname{Re}D,\operatorname{Im}D\) have determinant zero only when
\[
 (\eta_1-\eta_2)\cdot(t-u)\in\pi\Z ,
\]
a union of null hyperplanes. Thus \(D=0\) almost everywhere. The two rank-one positive operators \(ff^*\) and \(gg^*\) are equal, so if not both zero, their images are the same one-dimensional subspace and their norms agree. This gives the global phase equivalence.

\subsection{Dense and residual sets of windows}
For density replace \(w_0\) by an arbitrary initial complex \(L^2\) window, real window for the real topology, or nonnegative window for the cone topology. The estimate \eqref{isolate} only needs square integrability of that initial term, so still holds. Impose an additional arbitrarily small positive number in the minimum in \eqref{small}; then the \(L^2\) norm of the added sum is as small as desired, while all the preceding tail/sampling limits and kernel argument hold unchanged. This proves density relatively in each stated space.

For the residual assertion, choose an orthonormal basis of \(L^2(\R^d)\) and for each integer \(l\ge1\) restrict objects by
\[
 \|f\|_2\le l,\qquad
 \|\mathbf1_{|t|>R}f\|_2\le l\min(1,\epsilon_R)^{1/l}\quad(R\ge1).
\]
These sets are increasing and weakly compact since Hilbert norms of bounded linear projections are weakly lower semicontinuous. Their union is \(\mathcal T_\epsilon\): choose \(l\) large relative to the given norm, \(C\) and \(1/s\); when \(\epsilon_R\ge1\), the norm bound suffices. Restrict simultaneously \(\|A\|,\|A^{-1}\|,|b|\le l\), a compact parameter family: limits stay invertible by the inverse bound. For any integer \(m\ge1\) and finite deletion index set \(S\subset\Z^{2d}\), call a window bad at \((l,m,S)\) if there are two such signals with first \(m\)-coordinate phase distance at least \(1/m\), and such a parameter with equality of magnitudes on all grid indices outside \(S\). The bad set is strongly closed in \(L^2\): given a converging sequence of bad windows, extract converging parameters and weakly converging witnesses; every fixed time-frequency shifted window converges strongly because time-frequency shifts are isometries and strongly continuous, so pairing with the bounded weakly converging witnesses passes to the limit. All remaining equalities and the finite-coordinate distance lower bound pass to the limit. The complement of the desired class is the countable union of these closed sets. Indeed if an ambiguity exists, the full phase distance is positive and the coordinate distances converge to it, so some \(m\) satisfies the lower bound; some \(l\) covers both objects and the parameter, and every finite deletion occurs in the enumeration. Conversely all these witnesses are ambiguities. Hence the desired class is \(G_\delta\); density proved above gives the claimed dense \(G_\delta\). The same reasoning for compact support replaces the object restrictions by bounded norm and support in a ball of radius \(l\).

For example the tail sequence \(\epsilon_R=(1+R)^{-1}\) covers every signal with a positive-order time moment \(\int(1+|t|)^a|f(t)|^2dt<\infty\) for some \(a>0\): its tail norm is at most a constant times \((1+R)^{-a/2}\). Countably many prescribed tail sequences may also be covered at once by a single dominating sequence tending to zero: choose increasing integer thresholds \(R_n\) so that all of the first \(n\) sequences remain below \(1/n\) from \(R_n\) onward, and use \(1/n\) between \(R_n,R_{n+1}\). For each original tail bound finitely many initial radii may be absorbed into its constant. This does not assert that one window covers all possible tail sequences.

\section{Non-uniqueness and compact-window obstructions}
We finish with a direct ambiguity construction, consistent with the earlier non-uniqueness results of Grohs and Liehr \cite{GL,GL2}. It also explains the role of decay and compact support in the positive results. Let \(w\ne0\) and put \(h(t)=\overline{w(-t)}\). For \(u=(a,\beta)\in\R^{2d}\), define
\[
 h_u(t)=e^{i\beta\cdot(t-a/2)}h(t-a),\qquad
 [u,z]=\beta\cdot x-a\cdot\xi,\quad z=(x,\xi).
\]
Then
\begin{equation}\label{reflection}
 e^{ix\cdot\xi/2}V_wh_u(z)\ \in\ e^{i[u,z]/2}\R .
\end{equation}
In fact \(\overline{w(a-t)}w(t-x)\) changes into its conjugate under \(t\mapsto a+x-t\). Its Fourier integral with frequency \(\xi-\beta\), after extracting the center phase \(e^{-i(\xi-\beta)\cdot(a+x)/2}\), is real by this symmetry. Multiplication by \(e^{-i\beta\cdot a/2}\) yields exactly \eqref{reflection}.

Choose a nonzero \(u\) with \([u,Ak]\in2\pi\Z\) for all \(k\in\Z^{2d}\); write $J=\left(\begin{smallmatrix}0&I_d\\-I_d&0\end{smallmatrix}\right)$, so $[u,z]=(Ju)\cdot z=u^{\mathsf T}J^{\mathsf T}z$. Choose any nonzero $m\in\Z^{2d}$ and take $u=J^{-1}(2\pi A^{-\mathsf T}m)$. Then $[u,Ak]=2\pi m\cdot k$. Then on the affine lattice the normalized phase difference in \eqref{reflection} is a constant modulo \(\pi\). It follows that
\[
 f_+=h+i e^{-i[u,b]/2}h_u,\qquad f_-=h-i e^{-i[u,b]/2}h_u
\]
have identical magnitudes at every sample: their normalized common-phase transforms are a real scalar plus or minus a purely imaginary scalar. The vectors are inequivalent because \(h,h_u\) are linearly independent. Indeed if proportional their equal norms force a proportionality of modulus one; with \(a\ne0\), \(|h|\) would be periodic along \(a\), contrary to nonzero square integrability (integrate on a slab and all of its translates). If \(a=0,\beta\ne0\), it would be supported on a countable union of modulation-level hyperplanes of measure zero. The same argument applies to the pair \(h_v,h_{v+u}\) for any \(v\), with the same phase difference by bilinearity and the same non-proportionality via composition of time-frequency shifts.

This proves failure of injectivity on all \(L^2\) for every full-rank affine lattice, and retains regularity of these specific signals: if the window has some positive exponential absolute moment, so do both signals (possibly use a smaller exponent, with translations changing the bound by a constant); likewise any positive-order time \(L^2\) moment is preserved. Thus a window with such a moment cannot retrieve all signals with some such positive moment. The window \eqref{window} indeed lacks any positive exponential absolute moment: near radii \(r=e^{2\pi k}\), take shells of fixed width in \(r\); there \(r(1-\cos\log r)=O(r^{-1})\), so its amplitude is at least a constant times $e^{-C\sqrt r}$. More explicitly on $r\in[R,R+1]$, $R=e^{2\pi k}$, one has $|\log(r/R)|\le1/R$ and $r(1-\cos\log r)\le (R+1)/(2R^2)$. The Euclidean radial shell in $t$ has volume comparable to $R^{d-1}$, and $|t|=\sqrt{r^2-1}\ge R-1$. Its weighted integral is bounded below by $cR^{d-1}\exp(\sigma(R-1)-C\sqrt R)$, tending to infinity for every $\sigma>0$. The tail-adapted construction likewise does not make a stronger arbitrary-decay claim.

Any compactly supported window fails on the class of all compactly supported signals, by the displayed ambiguity. In one dimension, for fixed support \([-B,B]\), a window supported in an interval of length less than \(2B\) fails even on the continuous full-plane STFT: choose two nonzero signal blocks near opposite ends separated by more than that length; no translated window simultaneously overlaps both blocks, so their relative sign is undetectable. For window support contained in an interval of length \(2B\), on a rectangular lattice take a nonzero dual direction as in \eqref{reflection} of pure modulation type \(a=0\). A common translation \(v\) places the reflected-window support entirely inside \([-B,B]\); the two resulting ambiguous signals are supported there. Compactly supported windows are dense in \(L^2\) (and relatively in its real and nonnegative variants), so the complement of the universal compact-support retrieval class is also dense despite the good class being a dense \(G_\delta\).

\section*{AI assistance and author responsibility}
OpenAI ChatGPT assisted with mathematical reasoning, literature examination, editing and LaTeX typesetting. The authors take full responsibility for the content of this paper.

\par\noindent\textit{Lean 4 formalization.} The numbered results are formalized in Lean 4; the source and verification information are available at \href{https://github.com/alizeisnotalice/Lean-Formalizations/tree/10bb04e80d3cc6d1bbc9ca14e266246153490368/a-single-window-for-stft-phase-retrieval-on-every-affine-lattice}{the fixed paper-specific repository commit.}

\end{document}